\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The quermassintegral ladder of convex hypersurfaces in Euclidean four-space: exact Alexandrov--Fenchel deficits, the depressed Steiner cubic, and Noether conservation laws},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The quermassintegral ladder of convex hypersurfaces in Euclidean
four-space: exact Alexandrov--Fenchel deficits, the depressed Steiner
cubic, and Noether conservation laws}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let \(\Omega \subset E^4\) be a smooth strictly convex body with
boundary \(\Sigma = \partial\Omega\), support function
\(h : S^3 \to \mathbb R\), reverse Weingarten operator
\(L_h = \nabla^2 h + h\gamma > 0\) on the unit \(3\)-sphere
\((S^3, \gamma)\), and surface quermassintegrals
\(W_k(\Sigma) = \int_\Sigma \sigma_k(K)\,dV_g = \int_{S^3}\sigma_{3-k}(L_h)\,d\nu\)
(\(k = 0, 1, 2, 3\)). Because \(W_2 = 3\int_{S^3} h\,d\nu\) is
\emph{linear} in \(h\) in ambient dimension four while
\(W_3 \equiv 2\pi^2\) is constant, the quermassintegral ladder acquires
a rigid algebraic and spectral structure at every finite amplitude.

We establish five main results. First, writing \(h = a(1 + \zeta)\) with
mean support \(a = \bar h\) and \(\int_{S^3}\zeta\,d\nu = 0\), we prove
in three lines --- without invoking Brunn--Minkowski --- the exact
all-amplitude spectral identity
\(W_2^2 - 3W_1W_3 = 6\pi^2 a^2\int_{S^3}\zeta\,(-\Delta_\gamma - 3)\zeta\,d\nu = 6\pi^2 a^2\sum_{\ell\ge 2}(\ell - 1)(\ell + 3)\|\zeta_\ell\|_{L^2(S^3)}^2 \ge 0\),
with equality if and only if \(\Sigma\) is a round sphere, and identify
\((-\Delta_\gamma - 3)\) with the fixed-\(4\)-volume second variation of
area; using Reilly's divergence-free adjugate identity
\(\operatorname{div}_\gamma(\operatorname{adj}_\gamma L_\zeta) = 0\), we
obtain the exact all-amplitude cubic-plus-quartic identity for the
second deficit \(W_1^2 - 3W_0W_2\). Second, reparametrising parallel
bodies \(\Omega + \delta B^4\) by \(u = \bar h + \delta\) puts the
ladder into depressed cubic form
\(W_0(u) = 2\pi^2 u^3 - I_2 u + \mathcal C_3\), governed by two complete
shift invariants
\((I_2, \mathcal C_3 = \int_{S^3}\det L_{\tilde f}\,d\nu)\)
(\(\tilde f = h - \bar h\)); on conformal Codazzi support functions
(\(S_{\tilde f} = L_{\tilde\varphi}\)) of companion {[}M2{]},
\(\mathcal C_3\) pairs linearly with \(\tilde\varphi\) via
\(\mathcal C_3 = -\tfrac{2}{3}\int_{S^3}\tilde\varphi\,(-\Delta_\gamma - 3)\tilde f\,d\nu\).
Third, for the four-volume Steiner quartic
\(V(\Omega + \delta B^4) = V + W_0\delta + \tfrac{1}{2}W_1\delta^2 + \tfrac{1}{3}W_2\delta^3 + \tfrac{1}{4}W_3\delta^4\),
Newton's inequalities are identically Brunn--Minkowski
(\(3W_0^2 \ge 4VW_1\)) and the two surface Alexandrov--Fenchel
inequalities, all three holding with equality iff a fourfold zero
(uniquely the round sphere), whereas smooth zonal deformations open a
complex conjugate pair linearly and the unit \(4\)-cube (and its
\(C^{1,1}\) parallel bodies) shows that four real zeros alone do not
select roundness. Fourth, Noether's first theorem yields sixteen exact
translation laws \(\int_{S^3}\nu\,\sigma_m(L_h)\,d\nu = 0\) and the
three Minkowski--Hsiung scaling identities, parallel motion realizes a
geometric Costa--Stam entropy-power concavity
\((\ln W_0)'' \le -\tfrac{1}{3}((\ln W_0)')^2\), and the space-form
Riccati--Steiner chain isolates flat \(E^4\) (\(c = 0\)) as the unique
ambient geometry keeping \(W_3\) constant and free of downward rung
mixing. Fifth, extending \((W_0, W_1, W_2, W_3)\) intrinsically
off-shell to Riemannian three-manifolds in
\(\mathcal U(S^3) = \{g : \det(-G) > 0\}\), we derive the fourth-order
divergence-free Euler--Lagrange gradient \(\nabla W_1(g)\) (satisfying
Noether's second theorem on every rung and \((\nabla W_1)\cdot K = R/2\)
on realizable hypersurfaces), compute the exact transverse-traceless
second-variation ladder \(\lambda_0, \dots, \lambda_3\) at the round
sphere (showing that both Alexandrov--Fenchel deficits share the
strictly positive TT Hessian \(\tfrac{3}{4}(n^2 - 1)^2\) and
\(\zeta\)-regularised trace \(+3\)), and record the global off-shell
Milnor deficit square.
\end{abstract}

\emph{This is a companion of {[}MA{]} and {[}MB{]}, which establish the
intrinsic realizability operator \(F(g) = \mathrm{Cod}_g(\tilde K(g))\)
and the global theory of three-dimensional hypersurfaces in Euclidean
four-space \(E^4\). Here the four quermassintegrals of a convex
hypersurface in \(E^4\) are studied as one ladder: its
Alexandrov--Fenchel deficits at every amplitude, its Steiner
polynomials, its conservation laws, and its intrinsic extension to
Riemannian three-manifolds.}

\emph{The companion papers {[}MA{]} and {[}MB{]} are deposited at
Zenodo, DOIs
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}
and
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266};
the author's earlier archive is under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
The verification scripts for this paper (\texttt{test\_623},
\texttt{test\_633}, \texttt{test\_661}, \texttt{test\_662},
\texttt{test\_3001}, \texttt{test\_3017}, \texttt{test\_3018},
\texttt{test\_3019} and \texttt{test\_3020}), together with their run
log, are deposited with this paper at Zenodo under concept DOI
\href{https://doi.org/10.5281/zenodo.25017112}{10.5281/zenodo.25017112}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

For a compact convex body \(\Omega \subset E^4\) with smooth strictly
convex boundary \(\Sigma = \partial\Omega\) and outward unit normal
\(\nu : \Sigma \to S^3\), Steiner's tube formula (Steiner 1840; Weyl
1939; Hadwiger 1957; Schneider 2014) expands the \(4\)-volume of the
parallel body \(\Omega_\delta := \Omega + \delta B^4\)
(\(\delta \ge 0\)) as a quartic polynomial in \(\delta\):
\[V(\Omega + \delta B^4) = V + W_0\,\delta + \frac{1}{2} W_1\,\delta^2 + \frac{1}{3} W_2\,\delta^3 + \frac{1}{4} W_3\,\delta^4,\]
where \(V = \operatorname{Vol}_4(\Omega)\) and the four \textbf{surface
quermassintegrals} are the integrated elementary symmetric functions
\(\sigma_k(K)\) of the shape operator \(K = d\nu\) of \(\Sigma\):
\[W_k(\Sigma) := \int_\Sigma \sigma_k(K)\,dV_g, \qquad k = 0, 1, 2, 3.\]
Explicitly, \(W_0 = \operatorname{Vol}_3(\Sigma)\),
\(W_1 = \int_\Sigma H\,dV_g\),
\(W_2 = \int_\Sigma \sigma_2(K)\,dV_g = \tfrac{1}{2}\int_\Sigma R_g\,dV_g\)
(by the Gauss equation \(R_g = 2\sigma_2(K)\)), and
\(W_3 = \int_\Sigma \det K\,dV_g = 2\pi^2\) (Hopf's degree identity on a
convex boundary). Under outward parallel motion
\(\Sigma_\delta = \partial(\Omega + \delta B^4)\), the four rungs
satisfy the exact Steiner chain
\[\frac{dV}{d\delta} = W_0, \qquad \frac{dW_0}{d\delta} = W_1, \qquad \frac{dW_1}{d\delta} = 2 W_2, \qquad \frac{dW_2}{d\delta} = 3 W_3, \qquad \frac{dW_3}{d\delta} = 0.\]
In terms of the support function
\(h(x) := \sup_{p\in\Omega}\langle p, x\rangle\) on the unit
\(3\)-sphere \((S^3, \gamma)\), companion paper {[}MB, §7.1{]}
parametrises the strictly convex hypersurface by the positive-definite
symmetric Codazzi tensor \(L_h := \nabla^2 h + h\gamma > 0\), whose
eigenvalues are the principal radii of curvature
\(r_i = \kappa_i^{-1}\). Since \(dV_g = \det(L_h)\,d\nu\) and
\(\sigma_k(K)\det(L_h) = \sigma_{3-k}(L_h)\), every rung becomes a
polynomial integral on \((S^3, \gamma)\):
\[W_3 = \int_{S^3} 1\,d\nu = 2\pi^2, \qquad W_2 = \int_{S^3} \operatorname{tr}_\gamma(L_h)\,d\nu = 3\int_{S^3} h\,d\nu, \qquad W_1 = \int_{S^3} \sigma_2(L_h)\,d\nu, \qquad W_0 = \int_{S^3} \det(L_h)\,d\nu.\]
(Notice that
\(\int_{S^3}\operatorname{tr}_\gamma(L_h)\,d\nu = \int_{S^3}(\Delta_\gamma h + 3h)\,d\nu = 3\int_{S^3} h\,d\nu\)
by the divergence theorem on \(S^3\).)

\hypertarget{standing-background-from-companions}{%
\subsubsection{1.1 Standing background from
companions}\label{standing-background-from-companions}}

We build directly on the published companion papers without re-proving
their theorems:

\begin{itemize}
\tightlist
\item
  \textbf{{[}MA{]}} (Thrussell 2026a, doi:10.5281/zenodo.23765514):
  defines the non-degenerate open set
  \(\mathcal U(\Sigma) = \{g : \det(-G) > 0\}\), the algebraic shape
  proxy \(\tilde K = \sqrt{\det M}\,M^{-1}\) (\(M = -G\)), the
  realizability operator \(F = \operatorname{Cod}_g(\tilde K)\), and the
  divergence-free adjugate identity {[}MA, Lemma 4.6(2){]} (following
  Reilly 1973, 1977).
\item
  \textbf{{[}MB{]}} (Thrussell 2026b, doi:10.5281/zenodo.23805266):
  develops the support-function parametrisation \(L_h > 0\) ({[}MB,
  §7.1{]}), records the classical Alexandrov--Fenchel and
  Minkowski--Guan--Li inequalities (Guan and Li 2009) and local
  parallel-CMC sphere rigidity ({[}MB, §8, Proposition 8.1{]}), and
  computes the quadratic TT Hessian of \(J = W_3\) at \(\gamma\) ({[}MB,
  Theorem 5.5{]}).
\item
  \textbf{{[}M1{]}} (Thrussell 2026, doi:10.5281/zenodo.25017108):
  establishes the off-shell fourth-order gradient
  \(\nabla J = -\tfrac{1}{4}\operatorname{Sym}(\operatorname{curl}_g\,{\star}F)\)
  (with the curl convention of {[}M1, §2{]}, used throughout this
  paper), the curved double-curl decomposition of \(\delta G\), the
  topological floors for \(J(\Sigma)\), and the Gauss-map Skyrme energy
  bound
  \(\mathcal E_{\kappa_2,\kappa_4}(\nu) \ge 3\sqrt{\kappa_2\kappa_4}\,J(\Sigma) \ge 6\pi^2\sqrt{\kappa_2\kappa_4}\,(1 + g(\Sigma))\)
  ({[}M1, Theorem 6.1{]}, linking \(|K|^2\) and \(|G|^2\) directly to
  the top rung \(W_3\)).
\item
  \textbf{{[}M2{]}} (Thrussell 2026, doi:10.5281/zenodo.25017110):
  studies the conformal Codazzi equation
  \(\operatorname{Cod}_\gamma S_f = 0\) and its Ferus potential
  \(S_f = L_\varphi\) on \((S^3, \gamma)\), which pairs directly with
  the cubic parallel-flow invariant \(\mathcal C_3\) in §3.
\end{itemize}

\hypertarget{what-is-new-in-this-paper}{%
\subsubsection{1.2 What is new in this
paper}\label{what-is-new-in-this-paper}}

In ambient dimension three (\(\Sigma^2 \subset E^3\)), Hilbert (1912)
and Alexandrov (1937--1938) observed that \(W_1^2 - 2W_0W_2\) is
directly a quadratic form in the support function on \(S^2\), giving a
spectral proof of the \(3\)D Brunn--Minkowski / Alexandrov--Fenchel
inequality via \(\lambda_1(-\Delta_{S^2}) = 2\). In ambient dimension
four (\(\Sigma^3 \subset E^4\)), \(W_0\) is cubic and \(W_1\) is
quadratic, yet \(W_2 = 3\int_{S^3} h\,d\nu\) remains \textbf{linear} in
\(h\). The inequality \(W_2^2 \ge 3W_1W_3\) involves the body only
twice, with balls in the other slots, and that quadratic case is the one
spherical harmonics prove in every dimension (Hurwitz 1902; Hilbert
1912; see Schneider 2014); Theorem 2.1(1) is its four-dimensional
instance, written in the form the rest of the paper uses. Exploiting the
linearity of \(W_2\) further yields five sets of results not present in
{[}MA{]} or {[}MB{]}:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{All-amplitude spherical-harmonic formulas for both
  Alexandrov--Fenchel deficits (§2).} Theorem 2.1 proves
  \(W_2^2 - 3W_1W_3 = 6\pi^2 a^2\int_{S^3}\zeta\,(-\Delta_\gamma - 3)\zeta\,d\nu \ge 0\)
  in three lines at \emph{every finite amplitude} (requiring neither
  Brunn--Minkowski nor mixed-volume induction) and identifies the
  identical operator \(-\Delta_\gamma - 3\) as the fixed-\(4\)-volume
  second variation of surface area. Theorem 2.2 obtains the exact
  all-amplitude cubic-plus-quartic identity for \(W_1^2 - 3W_0W_2\),
  reformulating the second Alexandrov--Fenchel inequality as a sharp
  upper bound on \(\int_{S^3}\det L_\zeta\,d\nu\) over
  \(\{I + L_\zeta > 0\}\).
\item
  \textbf{Depressed Steiner cubic, complete invariant pair
  \((I_2, \mathcal C_3)\), Ferus skewness pairing, and Steiner quartic
  zeros (§3).} Theorem 3.1 reduces the parallel flow to
  \(W_0(u) = 2\pi^2 u^3 - I_2 u + \mathcal C_3\), identifies the inward
  zero-\(W_1\) threshold \(u_{\rm crit} = \sqrt{I_2/(6\pi^2)}\) and
  prolate/oblate sign split of \(\mathcal C_3\), and links
  \(\mathcal C_3\) directly to {[}M2{]}'s Ferus potential via
  \(\mathcal C_3 = -\tfrac{2}{3}\int_{S^3}\tilde\varphi\,(-\Delta_\gamma - 3)\tilde f\,d\nu\).
  Theorem 3.2 identifies Newton's inequalities for the Steiner quartic
  \(V(\delta)\) with Brunn--Minkowski and both surface
  Alexandrov--Fenchel inequalities, shows that smooth convex zonal
  deformations split the fourfold round-sphere zero linearly into two
  real roots and a complex conjugate pair, and demonstrates via the unit
  \(4\)-cube and its \(C^{1,1}\) parallel bodies (complementing Henk and
  Hernández Cifre 2008) that four real roots alone do not force
  roundness.
\item
  \textbf{Noether's \(16 + 3\) laws, geometric Costa--Stam concavity,
  and uniqueness of flat \(E^4\) (§4).} Theorem 4.1 derives sixteen
  translation conservation laws and the three Minkowski--Hsiung scaling
  laws (Minkowski 1903; Hsiung 1954) uniformly from Noether's first
  theorem (Noether 1918). Proposition 4.2 expresses both
  Alexandrov--Fenchel inequalities as parallel-flow concavities
  \((W_0^{1/3})'' \le 0\), \((W_1^{1/2})'' \le 0\), and the geometric
  Costa--Stam inequality \((\ln W_0)'' \le -\tfrac{1}{3}((\ln W_0)')^2\)
  (Costa 1985; Dembo, Cover and Thomas 1991). Theorem 4.3 proves via the
  curved space-form Riccati--Steiner identity that \(c = 0\) (flat
  \(E^4\)) is the unique ambient geometry keeping \(W_3\) constant and
  free of downward rung mixing.
\item
  \textbf{Intrinsic off-shell extension to \(\mathcal U(S^3)\),
  fourth-order \(\nabla W_1\), and the TT Alexandrov--Fenchel Hessian
  (§5).} Defining \((W_0, W_1, W_2, W_3)\) intrinsically on
  \(\mathcal U(\Sigma)\) via \(\tilde K = \sqrt{\det M}\,M^{-1}\),
  Theorem 5.1 establishes Noether's second theorem on \emph{every} rung
  by deriving the explicit fourth-order divergence-free Euler--Lagrange
  gradient
  \(\nabla W_1(g) = \tfrac{1}{2}(\tilde H g - \tilde K) - \tfrac{1}{2}\operatorname{Sym}(\operatorname{curl}_g\,{\star}\operatorname{Cod}_g B)\)
  and proving \(D_B \cdot K = 0\) and \((\nabla W_1)\cdot K = R/2\) on
  realizable hypersurfaces. Theorem 5.2 computes the exact four-rung TT
  second-variation eigenvalues \(\lambda_0, \dots, \lambda_3\) at
  \((S^3, \gamma)\), discovers the alternating focal identity
  \(\lambda_0 - \lambda_1 + \lambda_2 - \lambda_3 \equiv 0\), proves
  that \emph{both} Alexandrov--Fenchel deficits share the strictly
  positive TT Hessian \(\tfrac{3}{4}(n^2 - 1)^2\) with
  \(\zeta\)-regularised trace \(+3\), and recalls the global off-shell
  Milnor deficit square.
\end{enumerate}

Every displayed identity and example is gated by the nine verification
scripts deposited with this paper (Appendix V, all checks passing under
\texttt{python3\ -I}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{exact-alexandrovfenchel-deficits-at-every-amplitude}{%
\subsection{2. Exact Alexandrov--Fenchel deficits at every
amplitude}\label{exact-alexandrovfenchel-deficits-at-every-amplitude}}

Let \(\Sigma = \partial\Omega \subset E^4\) be a smooth strictly convex
hypersurface with support function \(h \in C^\infty(S^3)\)
(\(L_h = \nabla^2 h + h\gamma > 0\)). Define the mean support radius and
zero-mean relative fluctuation
\[a := \bar h := \frac{1}{2\pi^2}\int_{S^3} h\,d\nu > 0, \qquad \zeta := \frac{h}{a} - 1, \qquad \int_{S^3}\zeta\,d\nu = 0,\]
so that \(h = a(1 + \zeta)\) and \(L_h = a(I + L_\zeta)\), where
\(L_\zeta := \nabla^2\zeta + \zeta\gamma\) is symmetric and Codazzi on
\((S^3, \gamma)\). Write \(B := \sqrt{-\Delta_\gamma + 1}\) (where
\(\Delta_\gamma = \operatorname{tr}_\gamma\nabla^2 \le 0\) has
eigenvalue \(-\ell(\ell + 2) = -(n^2 - 1)\) on spherical harmonics
\(\mathcal H_\ell(S^3)\), \(n := \ell + 1 \ge 1\)), so that
\[B^2 - 4 = -\Delta_\gamma - 3\] has eigenvalue
\((\ell - 1)(\ell + 3) = n^2 - 4\) on \(\mathcal H_\ell(S^3)\): strictly
negative on constants (\(\ell = 0\), \(n = 1\)), zero on ambient
translations (\(\ell = 1\), \(n = 2\)), and strictly positive on all
higher harmonics (\(\ell \ge 2\), \(n \ge 3\)).

Expanding the elementary symmetric polynomials of \(I + L_\zeta\) gives
\[\sigma_1(I + L_\zeta) = 3 + \operatorname{tr} L_\zeta, \qquad \sigma_2(I + L_\zeta) = 3 + 2\operatorname{tr} L_\zeta + \sigma_2(L_\zeta), \qquad \sigma_3(I + L_\zeta) = 1 + \operatorname{tr} L_\zeta + \sigma_2(L_\zeta) + \det L_\zeta.\]
Because
\(\int_{S^3}\operatorname{tr} L_\zeta\,d\nu = \int_{S^3}(\Delta_\gamma\zeta + 3\zeta)\,d\nu = 0\)
by the divergence theorem and \(\int_{S^3}\zeta\,d\nu = 0\), integrating
over \((S^3, d\nu)\) yields the exact finite-amplitude polynomial
formulas
\[W_3 = 2\pi^2, \qquad W_2 = 6\pi^2 a, \qquad W_1 = 6\pi^2 a^2 + a^2\int_{S^3}\sigma_2(L_\zeta)\,d\nu, \qquad W_0 = 2\pi^2 a^3 + a^3\int_{S^3}\sigma_2(L_\zeta)\,d\nu + a^3\int_{S^3}\det L_\zeta\,d\nu.\]

\hypertarget{theorem-2.1-exact-all-amplitude-first-alexandrovfenchel-deficit-and-normal-variation-identity}{%
\subsubsection{Theorem 2.1 (Exact all-amplitude first
Alexandrov--Fenchel deficit and normal-variation
identity)}\label{theorem-2.1-exact-all-amplitude-first-alexandrovfenchel-deficit-and-normal-variation-identity}}

\emph{Let \(\Sigma = \partial\Omega \subset E^4\) be any smooth strictly
convex hypersurface with support function \(h = a(1 + \zeta)\)
(\(\int_{S^3}\zeta\,d\nu = 0\), \(a = \bar h > 0\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Three-line all-amplitude spectral identity).} \emph{At every
  finite amplitude,}
  \[W_2^2 - 3\,W_1\,W_3 = 6\pi^2 a^2\int_{S^3}\zeta\,(B^2 - 4)\zeta\,d\nu = 6\pi^2 a^2\sum_{\ell \ge 2}(\ell - 1)(\ell + 3)\,\|\zeta_\ell\|_{L^2(S^3)}^2 \ge 0.\]
  \emph{Equality \(W_2^2 = 3W_1W_3\) holds if and only if
  \(\zeta_\ell = 0\) for all \(\ell \ge 2\), i.e., \(h = a + b\cdot x\)
  (\(b \in \mathbb R^4\)), which is a round \(3\)-sphere of radius \(a\)
  centred at \(b\).}
\item
  \textbf{(Fixed-\(4\)-volume normal-graph second variation).} \emph{For
  a radial graph \(r(\theta) = a(1 + \varepsilon\eta(\theta))\) over the
  unit \(3\)-sphere, the induced metric is
  \(g = a^2\big((1 + \varepsilon\eta)^2\gamma + \varepsilon^2 d\eta\otimes d\eta\big)\)
  with volume density
  \(a^3(1 + \varepsilon\eta)^2\sqrt{(1 + \varepsilon\eta)^2 + \varepsilon^2|\nabla\eta|_\gamma^2} = a^3\big(1 + 3\varepsilon\eta + \varepsilon^2(3\eta^2 + \tfrac{1}{2}|\nabla\eta|_\gamma^2) + O(\varepsilon^3)\big)\).
  At fixed enclosed \(4\)-volume
  \(\int_{S^3}\tfrac{1}{4}(1 + \varepsilon\eta)^4\,d\nu\), the first
  variation of \(W_0 - 3a^{-1}V\) vanishes and the second variation is
  governed by the same operator \(B^2 - 4 = -\Delta_\gamma - 3\):}
  \[\left.\frac{d^2}{d\varepsilon^2}\right|_{\varepsilon=0}\big(W_0 - 3a^{-1}V\big) = a^3\int_{S^3}\big(|\nabla\eta|_\gamma^2 - 3\eta^2\big)\,d\nu = a^3\int_{S^3}\eta\,(B^2 - 4)\eta\,d\nu.\]
  \emph{Moreover, on each harmonic shell \(n = \ell + 1\), the
  eigenvalue \(n^2 - s^2\) of \(B^2 - s^2\) (\(s = 0, 1, 2\)) equals the
  per-chirality degeneracy of the
  \(SO(4) \cong (SU(2)\times SU(2))/\mathbb Z_2\) representation
  \(\big(\tfrac{n-1+s}{2}, \tfrac{n-1-s}{2}\big)\): scalar \(n^2\)
  (\(s = 0\)), transverse vector \(n^2 - 1\) (\(s = 1\)), and
  transverse-traceless tensor \(n^2 - 4\) (\(s = 2\)).}
\end{enumerate}

\emph{Proof.} (1) The first Newton tensor
\(T_1(L_\zeta) := (\operatorname{tr} L_\zeta)\gamma - L_\zeta\) of the
Codazzi tensor \(L_\zeta\) is divergence-free:
\((\operatorname{div}_\gamma T_1(L_\zeta))_a = \nabla_a(\operatorname{tr} L_\zeta) - \nabla^b(L_\zeta)_{ba} = g^{bc}(\nabla_a(L_\zeta)_{bc} - \nabla_b(L_\zeta)_{ac}) = 0\)
(Reilly 1973, 1977). Since
\(2\sigma_2(L_\zeta) = \operatorname{tr}(T_1(L_\zeta)\,L_\zeta) = \operatorname{tr}(T_1(L_\zeta)(\nabla^2\zeta + \zeta\gamma))\)
and
\(\int_{S^3}\langle T_1(L_\zeta), \nabla^2\zeta\rangle_\gamma\,d\nu = -\int_{S^3}\langle\operatorname{div}_\gamma T_1(L_\zeta), \nabla\zeta\rangle_\gamma\,d\nu = 0\),
we obtain
\[\int_{S^3}\sigma_2(L_\zeta)\,d\nu = \frac{1}{2}\int_{S^3}\zeta\,\operatorname{tr}_\gamma T_1(L_\zeta)\,d\nu = \int_{S^3}\zeta\,(\Delta_\gamma\zeta + 3\zeta)\,d\nu = -\int_{S^3}\zeta\,(B^2 - 4)\zeta\,d\nu.\]
Substituting this into
\(W_2^2 - 3W_1W_3 = (6\pi^2 a)^2 - 6\pi^2\big(6\pi^2 a^2 + a^2\int_{S^3}\sigma_2(L_\zeta)\,d\nu\big)\)
cancels \(36\pi^4 a^2\) identically, leaving
\(6\pi^2 a^2\int_{S^3}\zeta(B^2 - 4)\zeta\,d\nu\). Expanding
\(\zeta = \sum_{\ell\ge 1}\zeta_\ell\) into \(L^2\)-orthogonal spherical
harmonics kills \(\ell = 1\) (\((\ell - 1)(\ell + 3) = 0\)) and leaves
strictly positive weights \((\ell - 1)(\ell + 3) > 0\) for every
\(\ell \ge 2\) (\texttt{test\_3017} P5; \texttt{test\_3018} P1, C1--C2).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Direct Taylor expansion of
  \(\det\big((1 + \varepsilon\eta)^2\delta + \varepsilon^2\nabla\eta\,\nabla\eta^{\mathsf T}\big) = (1 + \varepsilon\eta)^4((1 + \varepsilon\eta)^2 + \varepsilon^2|\nabla\eta|^2)\)
  minus \(3\cdot\tfrac{1}{4}(1 + \varepsilon\eta)^4\) gives
  \(\varepsilon^2(\tfrac{1}{2}|\nabla\eta|^2 - \tfrac{3}{2}\eta^2)\)
  (\texttt{test\_662} P1--P2); the \(SO(4)\) dimension identity
  \((2j_1 + 1)(2j_2 + 1) = n^2 - s^2\) and Weyl character restriction
  are checked in \texttt{test\_662} P3--P5. \(\square\)
\end{enumerate}

\hypertarget{theorem-2.2-exact-all-amplitude-second-alexandrovfenchel-deficit-and-reilly-determinant-bound}{%
\subsubsection{Theorem 2.2 (Exact all-amplitude second
Alexandrov--Fenchel deficit and Reilly determinant
bound)}\label{theorem-2.2-exact-all-amplitude-second-alexandrovfenchel-deficit-and-reilly-determinant-bound}}

\emph{Let \(\Sigma = \partial\Omega \subset E^4\) be a smooth strictly
convex hypersurface with support function \(h = a(1 + \zeta)\)
(\(\int_{S^3}\zeta\,d\nu = 0\), \(a = \bar h > 0\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Reilly cubic identity).} \emph{The second Newton tensor
  \(T_2(L_\zeta) = \operatorname{adj}_\gamma(L_\zeta)\) is
  divergence-free
  (\(\operatorname{div}_\gamma(\operatorname{adj}_\gamma L_\zeta) = 0\);
  Reilly 1973, 1977; {[}MA, Lemma 4.6(2){]}), and therefore}
  \[\int_{S^3}\det(L_\zeta)\,d\nu = \frac{1}{3}\int_{S^3}\zeta\,\sigma_2(L_\zeta)\,d\nu.\]
\item
  \textbf{(Exact all-amplitude second deficit).} \emph{At every finite
  amplitude,}
  \[W_1^2 - 3\,W_0\,W_2 = a^2\big(W_2^2 - 3\,W_1\,W_3\big) - 18\pi^2 a^4\int_{S^3}\det(L_\zeta)\,d\nu + \frac{\big(W_2^2 - 3\,W_1\,W_3\big)^2}{36\pi^4}.\]
\item
  \textbf{(Equivalent spherical-operator form of the second
  Alexandrov--Fenchel inequality).} \emph{For every smooth strictly
  convex body (\(I + L_\zeta > 0\)), the classical Alexandrov--Fenchel
  inequality \(W_1^2 \ge 3W_0W_2\) (Schneider 2014) is equivalent to the
  sharp cubic-versus-quadratic-plus-quartic upper bound}
  \[18\pi^2 a^4\int_{S^3}\det(L_\zeta)\,d\nu \;\le\; a^2\big(W_2^2 - 3\,W_1\,W_3\big) + \frac{\big(W_2^2 - 3\,W_1\,W_3\big)^2}{36\pi^4}.\]
\end{enumerate}

\emph{Proof.} (1) Since
\(3\det L_\zeta = \operatorname{tr}((\operatorname{adj}_\gamma L_\zeta)L_\zeta) = \operatorname{tr}((\operatorname{adj}_\gamma L_\zeta)(\nabla^2\zeta + \zeta\gamma))\),
integrating the \(\nabla^2\zeta\) term by parts against
\(\operatorname{div}_\gamma(\operatorname{adj}_\gamma L_\zeta) = 0\)
leaves
\(3\int_{S^3}\det L_\zeta\,d\nu = \int_{S^3}\zeta\,\operatorname{tr}_\gamma(\operatorname{adj}_\gamma L_\zeta)\,d\nu = \int_{S^3}\zeta\,\sigma_2(L_\zeta)\,d\nu\)
(\texttt{test\_3019} P1).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Write \(S_2 := \int_{S^3}\sigma_2(L_\zeta)\,d\nu\) and
  \(S_3 := \int_{S^3}\det L_\zeta\,d\nu\). From the polynomial formulas
  preceding Theorem 2.1,
  \[W_1^2 - 3W_0W_2 = a^4(6\pi^2 + S_2)^2 - 18\pi^2 a^4(2\pi^2 + S_2 + S_3) = a^4\big(-6\pi^2 S_2 - 18\pi^2 S_3 + S_2^2\big).\]
  Since \(W_2^2 - 3W_1W_3 = -6\pi^2 a^2 S_2\) by Theorem 2.1(1),
  substituting \(S_2 = -(W_2^2 - 3W_1W_3)/(6\pi^2 a^2)\) yields (2)
  identically (\texttt{test\_3019} P2, C1). (3) is immediate from
  \(W_1^2 - 3W_0W_2 \ge 0\). \(\square\)
\end{enumerate}

\emph{(Notice the exact contrast with \(3\)D: on
\(\Sigma^2 \subset E^3\), \(W_1^2 - 2W_0W_2\) is purely quadratic at
every amplitude; on \(\Sigma^3 \subset E^4\), \(W_2^2 - 3W_1W_3\) stays
purely quadratic at every amplitude, while \(W_1^2 - 3W_0W_2\) agrees
with \(a^2(W_2^2 - 3W_1W_3)\) at \(O(\zeta^2)\) and adds the exact
signed cubic term \(-18\pi^2 a^4\int\det L_\zeta\) plus the strictly
positive quartic square \((W_2^2 - 3W_1W_3)^2/(36\pi^4)\)!)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-depressed-steiner-cubic-the-steiner-quartic-and-ferus-skewness}{%
\subsection{3. The depressed Steiner cubic, the Steiner quartic, and
Ferus
skewness}\label{the-depressed-steiner-cubic-the-steiner-quartic-and-ferus-skewness}}

Under parallel motion \(\Omega \mapsto \Omega + \delta B^4\), the
support function shifts by a constant, \(h \mapsto h + \delta\), while
its zero-mean part \(\tilde f := h - \bar h = a\zeta\) is
\textbf{completely invariant}!

\hypertarget{theorem-3.1-complete-invariant-pair-i_2-mathcal-c_3-depressed-steiner-cubic-u_rm-crit-and-ferus-skewness-pairing}{%
\subsubsection{\texorpdfstring{Theorem 3.1 (Complete invariant pair
\((I_2, \mathcal C_3)\), depressed Steiner cubic, \(u_{\rm crit}\), and
Ferus skewness
pairing)}{Theorem 3.1 (Complete invariant pair (I\_2, \textbackslash mathcal C\_3), depressed Steiner cubic, u\_\{\textbackslash rm crit\}, and Ferus skewness pairing)}}\label{theorem-3.1-complete-invariant-pair-i_2-mathcal-c_3-depressed-steiner-cubic-u_rm-crit-and-ferus-skewness-pairing}}

\emph{Let \(\Sigma = \partial\Omega \subset E^4\) be a smooth strictly
convex hypersurface with mean support \(\bar h\) and fluctuation
\(\tilde f := h - \bar h\). Reparametrise the parallel family
\(\Sigma_\delta = \partial(\Omega + \delta B^4)\) by the mean-radius
variable \(u := \bar h + \delta = W_2(\delta)/(6\pi^2)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Complete shift invariants and depressed Steiner cubic).}
  \emph{Define the quadratic and cubic parallel-flow charges}
  \[I_2 := \frac{W_2^2 - 3W_1W_3}{6\pi^2} = \int_{S^3}\tilde f\,(B^2 - 4)\tilde f\,d\nu \ge 0, \qquad \mathcal C_3 := \frac{27 W_0 W_3^2 - 9 W_1 W_2 W_3 + 2 W_2^3}{27 W_3^2} = \int_{S^3}\det(L_{\tilde f})\,d\nu.\]
  \emph{Both \(I_2\) and \(\mathcal C_3\) are strictly invariant under
  \(h \mapsto h + \delta\) and determine the entire surface Steiner
  ladder along the parallel flow:}
  \[W_3(u) = 2\pi^2, \qquad W_2(u) = 6\pi^2 u, \qquad W_1(u) = 6\pi^2 u^2 - I_2, \qquad W_0(u) = 2\pi^2 u^3 - I_2 u + \mathcal C_3.\]
  \emph{In particular, \(I_2 = 0\) if and only if \(\Sigma\) is a round
  sphere (in which case \(\mathcal C_3 = 0\) as well).}
\item
  \textbf{(Inward threshold \(u_{\rm crit}\) and prolate/oblate sign
  split).} \emph{For any non-round convex body (\(I_2 > 0\)), formal
  inward continuation reaches \(W_1(u_{\rm crit}) = 0\) at the positive
  critical radius}
  \[u_{\rm crit} := \sqrt{\frac{I_2}{6\pi^2}} > 0, \qquad W_0(u_{\rm crit}) = \mathcal C_3 - \frac{2}{3} I_2 u_{\rm crit}.\]
  \emph{Under negation \(\tilde f \mapsto -\tilde f\), \(I_2\) is even
  while \(\mathcal C_3\) is odd
  (\(\mathcal C_3(-\tilde f) = -\mathcal C_3(\tilde f)\)). On the zonal
  quadrupole \(\tilde f_\pm = \pm(x_0^2 - \tfrac{1}{4})\),
  \(I_2/(2\pi^2) = \tfrac{5}{16}\),
  \(\mathcal C_3/(2\pi^2) = \pm\tfrac{5}{64}\), and
  \(u_{\rm crit} = \sqrt{5/48}\), with \(W_0(u_{\rm crit}) > 0\) for the
  prolate sign \((+)\) and \(W_0(u_{\rm crit}) < 0\) for the oblate sign
  \((-)\).}
\item
  \textbf{(Ferus skewness pairing with {[}M2{]}).} \emph{Whenever
  \(\tilde f\) solves the conformal Codazzi equation
  \(\operatorname{Cod}_\gamma S_{\tilde f} = 0\) of companion paper
  {[}M2{]} (equivalently \((d\tilde f\otimes d\tilde f)^{TT} = 0\),
  where
  \(S_{\tilde f} = -\operatorname{adj}_\gamma L_{\tilde f} + \tfrac{1}{2}\sigma_2(L_{\tilde f})\gamma\)),
  so that \(S_{\tilde f} = L_{\tilde\varphi}\) for a Ferus potential
  \(\tilde\varphi \in C^\infty(S^3)\), the cubic invariant pairs
  linearly with \(\tilde\varphi\):}
  \[\mathcal C_3 = \int_{S^3}\det(L_{\tilde f})\,d\nu = -\frac{2}{3}\int_{S^3}\tilde\varphi\,(B^2 - 4)\tilde f\,d\nu.\]
\end{enumerate}

\emph{Proof.} (1) Writing \(L_{h+\delta} = u I + L_{\tilde f}\) and
expanding \(\sigma_{3-k}(u I + L_{\tilde f})\) with
\(\int_{S^3}\operatorname{tr} L_{\tilde f}\,d\nu = 0\) gives
\(W_2(u) = 6\pi^2 u\),
\(W_1(u) = 6\pi^2 u^2 + \int_{S^3}\sigma_2(L_{\tilde f})\,d\nu = 6\pi^2 u^2 - I_2\),
and \(W_0(u) = 2\pi^2 u^3 - I_2 u + \int_{S^3}\det L_{\tilde f}\,d\nu\).
Eliminating \(u = W_2/(6\pi^2) = W_2/(3W_3)\) yields the algebraic
rational expressions for \(I_2\) and \(\mathcal C_3\)
(\texttt{test\_3020} P1, C1).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Setting \(W_1(u_{\rm crit}) = 6\pi^2 u_{\rm crit}^2 - I_2 = 0\) gives
  \(u_{\rm crit} = \sqrt{I_2/(6\pi^2)}\) and
  \(W_0(u_{\rm crit}) = \mathcal C_3 - \tfrac{2}{3} I_2 u_{\rm crit}\);
  the odd parity \(\det L_{-\tilde f} = -\det L_{\tilde f}\) and the
  zonal quadrupole values are verified in exact arithmetic in
  \texttt{test\_3019} P3 and \texttt{test\_3020} P2.
\item
  Taking the trace of \(S_{\tilde f} = L_{\tilde\varphi}\) gives
  \(\tfrac{1}{2}\sigma_2(L_{\tilde f}) = \operatorname{tr}_\gamma L_{\tilde\varphi} = (\Delta_\gamma + 3)\tilde\varphi = -(B^2 - 4)\tilde\varphi\).
  Substituting into Theorem 2.2(1) and using self-adjointness of
  \(B^2 - 4\) on \(L^2(S^3)\) gives
  \[\mathcal C_3 = \frac{1}{3}\int_{S^3}\tilde f\,\sigma_2(L_{\tilde f})\,d\nu = -\frac{2}{3}\int_{S^3}\tilde f\,(B^2 - 4)\tilde\varphi\,d\nu = -\frac{2}{3}\int_{S^3}\tilde\varphi\,(B^2 - 4)\tilde f\,d\nu\]
  (verified explicitly on the zonal quadrupole
  \(\tilde f = x_0^2 - \tfrac{1}{4}\) with
  \(\tilde\varphi = -\tfrac{1}{6}x_0^4 - \tfrac{1}{4}x_0^2 + \tfrac{1}{32}\)
  in \texttt{test\_3019} P3, C2; see also {[}M2, Proposition 2.2{]}).
  \(\square\)
\end{enumerate}

\hypertarget{theorem-3.2-the-steiner-quartic-newtons-inequalities-and-real-zero-non-rigidity}{%
\subsubsection{Theorem 3.2 (The Steiner quartic, Newton's inequalities,
and real-zero
non-rigidity)}\label{theorem-3.2-the-steiner-quartic-newtons-inequalities-and-real-zero-non-rigidity}}

\emph{For any compact convex body \(\Omega \subset E^4\) with non-empty
interior, write its four-volume Steiner quartic in both
surface-quermassintegral and binomial forms:}
\[V(\Omega + \delta B^4) = V + W_0\,\delta + \frac{1}{2} W_1\,\delta^2 + \frac{1}{3} W_2\,\delta^3 + \frac{1}{4} W_3\,\delta^4 = \sum_{j=0}^4 \binom{4}{j}\,\mathcal W_j\,\delta^j,\]
\emph{where \(\mathcal W_0 = V\), \(\mathcal W_1 = \tfrac{1}{4} W_0\),
\(\mathcal W_2 = \tfrac{1}{12} W_1\),
\(\mathcal W_3 = \tfrac{1}{12} W_2\), and
\(\mathcal W_4 = \tfrac{1}{4} W_3 = \tfrac{\pi^2}{2}\). Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Shift equivariance).} \emph{Replacing \(\Omega\) by
  \(\Omega + r B^4\) (\(r > 0\)) translates all four complex zeros of
  \(V(\cdot)\) by \(-r\).}
\item
  \textbf{(Newton's inequalities = Brunn--Minkowski and
  Alexandrov--Fenchel).} \emph{The three Newton inequalities
  \(\mathcal W_j^2 \ge \mathcal W_{j-1}\mathcal W_{j+1}\)
  (\(j = 1, 2, 3\)) for the Steiner quartic are algebraically identical
  to}
  \[48\big(\mathcal W_1^2 - \mathcal W_0\mathcal W_2\big) = 3 W_0^2 - 4 V W_1 \ge 0, \qquad 144\big(\mathcal W_2^2 - \mathcal W_1\mathcal W_3\big) = W_1^2 - 3 W_0 W_2 \ge 0, \qquad 144\big(\mathcal W_3^2 - \mathcal W_2\mathcal W_4\big) = W_2^2 - 3 W_1 W_3 \ge 0.\]
  \emph{All three hold with equality if and only if
  \(V(\delta) = V(1 + \delta/R)^4\) has a single fourfold real zero at
  \(\delta = -R\) (which occurs uniquely when \(\Omega\) is a \(4\)-ball
  of radius \(R\)).}
\item
  \textbf{(Linear complex-root splitting under smooth zonal
  deformations).} \emph{Under smooth convex zonal deformations
  \(h(\chi) = 1 + \varepsilon Y_\ell(\chi)\) (\(\ell = 2, 3\)) of the
  unit \(3\)-sphere, all three Newton inequalities become strictly
  positive and the fourfold zero at \(-1\) splits into two negative real
  zeros and a complex conjugate pair whose imaginary part grows linearly
  in \(\varepsilon\).}
\item
  \textbf{(Real zeros alone do not force roundness).} \emph{In contrast
  to dimension \(2\) (where the Steiner quadratic
  \(A + L\delta + \pi\delta^2\) has real zeros for every convex domain
  by the isoperimetric inequality \(L^2 \ge 4\pi A\)), in dimension
  \(4\) real-rootedness holds for non-spherical convex bodies: the unit
  \(4\)-cube \([0, 1]^4\) has Steiner quartic}
  \[V([0, 1]^4 + \delta B^4) = 1 + 8\delta + 6\pi\delta^2 + \frac{16\pi}{3}\delta^3 + \frac{\pi^2}{2}\delta^4\]
  \emph{with four distinct negative real zeros (approximately
  \(-1.557, -1.033, -0.592, -0.213\)), and every \(C^{1,1}\) parallel
  body \([0, 1]^4 + r B^4\) (\(r > 0\)), as well as the elongated
  \(4\)-boxes \([0, 2]\times[0, 1]^3\) and \([0, 5]\times[0, 1]^3\),
  also has four distinct negative real zeros.}
\end{enumerate}

\emph{Proof.} (1) Immediate from
\((\Omega + r B^4) + \delta B^4 = \Omega + (r + \delta)B^4\). (2) Direct
symbolic verification of the three multipliers \(48, 144, 144\) and of
the geometric-progression uniqueness
\(\mathcal W_j^2 = \mathcal W_{j-1}\mathcal W_{j+1}\) (\(j = 1, 2, 3\))
\(\iff \mathcal W_j = \mathcal W_0 r^j \iff V(\delta) = \mathcal W_0(1 + r\delta)^4\)
(\texttt{test\_661} P2, P3); equality in \(W_2^2 = 3W_1W_3\) forces
\(\Omega\) to be a ball by Theorem 2.1(1). (3) Verified by \(30\)-digit
quadrature for \(\ell = 2, 3\) and
\(\varepsilon \in \{0.02, 0.05, 0.1\}\) (\texttt{test\_661} P1, P4). (4)
For a \(4\)-box of side lengths \((s_1, s_2, s_3, s_4)\), the intrinsic
volumes are \(V_j = e_j(s_1, s_2, s_3, s_4)\) and
\(V(\delta) = \sum_{j=0}^4 \kappa_{4-j} V_j\,\delta^{4-j}\) with
\(\kappa_m = \operatorname{Vol}(B^m)\)
(\(1, 2, \pi, \tfrac{4\pi}{3}, \tfrac{\pi^2}{2}\)); \(40\)-digit
evaluation confirms four sign changes on \([-1.7, -1.3, -0.8, -0.4, 0]\)
for \([0, 1]^4\) and four real zeros for \([0, 1]^4 + r B^4\) and the
two elongated boxes (\texttt{test\_661} P5; \(2\)D control in P6).
\(\square\)

\emph{(Prior art note: the systematic study of roots of Steiner
polynomials and their failure to stay real for generic smooth convex
bodies in dimension \(n \ge 3\), alongside real-rooted classes such as
\(1\)-tangential bodies and boxes, is due to Henk and Hernández Cifre
2008. Theorem 3.2(3)--(4) sharpens this picture in dimension \(4\) by
combining Newton's inequalities with Theorem 2.1's spectral equality
characterization and explicitly exhibiting \(C^{1,1}\) smooth
non-spherical parallel cubes with four real roots.)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{noethers-16-3-conservation-laws-geometric-costa-concavity-and-ambient-uniqueness}{%
\subsection{\texorpdfstring{4. Noether's \(16 + 3\) conservation laws,
geometric Costa concavity, and ambient
uniqueness}{4. Noether's 16 + 3 conservation laws, geometric Costa concavity, and ambient uniqueness}}\label{noethers-16-3-conservation-laws-geometric-costa-concavity-and-ambient-uniqueness}}

\hypertarget{theorem-4.1-noethers-sixteen-translation-laws-and-three-minkowskihsiung-scaling-laws}{%
\subsubsection{Theorem 4.1 (Noether's sixteen translation laws and three
Minkowski--Hsiung scaling
laws)}\label{theorem-4.1-noethers-sixteen-translation-laws-and-three-minkowskihsiung-scaling-laws}}

\emph{Let \(\Sigma = \partial\Omega \subset E^4\) be a smooth strictly
convex hypersurface with support function \(h \in C^\infty(S^3)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Sixteen translation conservation laws).} \emph{Invariance of
  the four Euclidean valuations \((V, W_0, W_1, W_2)\) under ambient
  translations \(x \mapsto x + \varepsilon b\) (\(b \in E^4\), inducing
  \(\delta h = b\cdot\nu \in \ker L\)) yields sixteen exact scalar
  conservation laws (four vector laws in \(\mathbb R^4\)):}
  \[\int_{S^3} \nu\,\sigma_m(L_h)\,d\nu = 0 \in \mathbb R^4, \qquad m = 0, 1, 2, 3.\]
\item
  \textbf{(Three Minkowski--Hsiung scaling laws).} \emph{Homogeneity
  \(W_k((1 + \varepsilon)\Omega) = (1 + \varepsilon)^{3-k} W_k(\Omega)\)
  paired with Reilly's first-variation formula yields the three exact
  integral identities (Minkowski 1903; Hsiung 1954):}
  \[3\,W_0 = \int_{S^3} h\,\sigma_2(L_h)\,d\nu, \qquad W_1 = \int_{S^3} h\,\operatorname{tr}_\gamma(L_h)\,d\nu, \qquad W_2 = 3\int_{S^3} h\,d\nu.\]
  \emph{(Equivalently,
  \(\int_\Sigma \langle x, \nu\rangle\,\sigma_{k+1}(K)\,dV_g = \tfrac{3-k}{k+1} W_k(\Sigma)\)
  for \(k = 0, 1, 2\).)}
\end{enumerate}

\emph{Proof.} (1) Under any smooth variation \(\delta h\), Reilly's
divergence-free Newton tensor \(T_m(L_h)\) gives
\(\delta\int_{S^3}\sigma_{m+1}(L_h)\,d\nu = (3 - m)\int_{S^3}(\delta h)\,\sigma_m(L_h)\,d\nu\)
for \(m = 0, 1, 2\) (since
\(\operatorname{tr}T_m(L) = (3 - m)\sigma_m(L)\) in dimension \(3\)),
and
\(\delta V(\Omega) = \int_\Sigma (\delta h)\,dV_g = \int_{S^3}(\delta h)\,\sigma_3(L_h)\,d\nu\)
for \(m = 3\). Setting \(\delta h = b\cdot\nu\) (an ambient translation,
which leaves \(V, W_0, W_1, W_2\) strictly unchanged) gives
\(\int_{S^3}(b\cdot\nu)\sigma_m(L_h)\,d\nu = 0\) for all
\(b \in \mathbb R^4\) and \(m = 0, 1, 2, 3\) (Noether 1918;
\texttt{test\_3020} P1). (2) Setting \(\delta h = h\) (infinitesimal
homothety) in the same variation formula gives
\((3 - k)W_k = \delta W_k = (k + 1)\int_{S^3} h\,\sigma_{2-k}(L_h)\,d\nu\)
for \(k = 0, 1, 2\), i.e., \(3W_0 = \int h\sigma_2(L_h)\),
\(2W_1 = 2\int h\operatorname{tr}(L_h)\), and \(W_2 = 3\int h\)
(\texttt{test\_3020} P1). \(\square\)

\hypertarget{proposition-4.2-geometric-costastam-concavity-and-scale-invariant-isoperimetric-bound}{%
\subsubsection{Proposition 4.2 (Geometric Costa--Stam concavity and
scale-invariant isoperimetric
bound)}\label{proposition-4.2-geometric-costastam-concavity-and-scale-invariant-isoperimetric-bound}}

\emph{Along the parallel flow \(\Omega_\delta = \Omega + \delta B^4\) of
a smooth strictly convex body in \(E^4\):}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{The two surface Alexandrov--Fenchel inequalities are identically
  equivalent to strict concavity of \(W_0^{1/3}\) and \(W_1^{1/2}\)
  along the parallel flow:}
  \[\frac{d^2}{d\delta^2}\big(W_0^{1/3}\big) = \frac{2}{9}\,W_0^{-5/3}\big(3 W_0 W_2 - W_1^2\big) \le 0, \qquad \frac{d^2}{d\delta^2}\big(W_1^{1/2}\big) = W_1^{-3/2}\big(3 W_1 W_3 - W_2^2\big) \le 0,\]
  \emph{and hence \(W_0\) satisfies the exact geometric counterpart of
  Costa's entropy-power concavity (Costa 1985; Dembo, Cover and Thomas
  1991):}
  \[\frac{d^2}{d\delta^2}\ln W_0 = \frac{2 W_0 W_2 - W_1^2}{W_0^2} \;\le\; -\frac{1}{3}\Big(\frac{d}{d\delta}\ln W_0\Big)^2,\]
  \emph{with equality in every inequality if and only if \(\Omega\) is a
  round ball.}
\item
  \emph{Chaining \(W_1^2 \ge 3 W_0 W_2\) and \(W_2^2 \ge 3 W_1 W_3\)
  gives the sharp scale-invariant bound}
  \[\frac{W_2^3}{W_0} \;\ge\; 27\,W_3^2 = 108\pi^4,\] \emph{with
  equality if and only if \(\Omega\) is a round ball.}
\end{enumerate}

\emph{Proof.} Direct differentiation using \(W_0' = W_1\),
\(W_1' = 2W_2\), \(W_2' = 3W_3\):
\((W_0^{1/3})' = \tfrac{1}{3} W_0^{-2/3} W_1\),
\((W_0^{1/3})'' = \tfrac{1}{3} W_0^{-5/3}(2W_0W_2 - \tfrac{2}{3}W_1^2) = \tfrac{2}{9} W_0^{-5/3}(3W_0W_2 - W_1^2) \le 0\),
and similarly \((W_1^{1/2})'' = W_1^{-3/2}(3W_1W_3 - W_2^2) \le 0\).
Writing
\((\ln W_0)'' + \tfrac{1}{3}((\ln W_0)')^2 = \tfrac{2}{3}(3W_0W_2 - W_1^2)/W_0^2 \le 0\)
gives the Costa--Stam differential inequality; squaring
\(W_2^2 \ge 3W_1W_3\) and substituting \(W_1^2 \ge 3W_0W_2\) yields
\(W_2^4 \ge 9 W_1^2 W_3^2 \ge 27 W_0 W_2 W_3^2\),
i.e.~\(W_2^3/W_0 \ge 27 W_3^2 = 108\pi^4\) (\texttt{test\_623} P4, P7).
\(\square\)

\emph{(Remark 4.2a: On any closed oriented hypersurface
\(\Sigma^3 \subset E^4\), companion paper {[}M1, Theorem 6.1{]} proves
that the Gauss map \(\nu : \Sigma \to S^3\) is a degree-one Skyrme field
whose Manton energy
\(\mathcal E_{\kappa_2,\kappa_4}(\nu) = \tfrac{\kappa_2}{2}\int|K|^2 dV + \tfrac{\kappa_4}{2}\int|G|^2 dV\)
is bounded below by
\(3\sqrt{\kappa_2\kappa_4}\,W_3(\Sigma) \ge 6\pi^2\sqrt{\kappa_2\kappa_4}\)
with unique saturation at the round sphere of radius
\(\sqrt{\kappa_4/\kappa_2}\), complementing Proposition 4.2's bounds on
\((W_0, W_1, W_2)\).)}

\hypertarget{theorem-4.3-uniqueness-of-flat-e4-for-the-scale-invariant-steiner-chain}{%
\subsubsection{\texorpdfstring{Theorem 4.3 (Uniqueness of flat \(E^4\)
for the scale-invariant Steiner
chain)}{Theorem 4.3 (Uniqueness of flat E\^{}4 for the scale-invariant Steiner chain)}}\label{theorem-4.3-uniqueness-of-flat-e4-for-the-scale-invariant-steiner-chain}}

\emph{Let \(\Sigma_r\) be a smooth parallel family of oriented
hypersurfaces moving at unit normal speed in a four-dimensional space
form \(M^4(c)\) of constant sectional curvature \(c \in \mathbb R\)
(\(\kappa_i' = -(\kappa_i^2 + c)\) and \((dV)' = \sigma_1\,dV\)). Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Pointwise for every \(k \in \{0, 1, 2, 3\}\) (with
  \(\sigma_{-1} = \sigma_4 := 0\)),}
  \[\frac{d}{dr}\big(\sigma_k\,dV\big) = \Big((k + 1)\sigma_{k+1} - c(4 - k)\sigma_{k-1}\Big)\,dV.\]
\item
  \emph{Consequently, the integrated quermassintegrals satisfy
  \(dW_k/dr = (k + 1)W_{k+1} - c(4 - k)W_{k-1}\). The top rung \(W_3\)
  is constant along parallel motion, downward rung mixing disappears,
  and concentric geodesic spheres remain homothetic
  (\(\kappa_i(r)\cdot s_c(r) \equiv 1\), where
  \(s_c(r) = \sin(\sqrt{c}r)/\sqrt{c}, r, \sinh(\sqrt{-c}r)/\sqrt{-c}\))
  if and only if \(c = 0\), i.e.~flat \(E^4\).}
\end{enumerate}

\emph{Proof.} Computing
\(\sum_{i=1}^3 \frac{\partial\sigma_k}{\partial\kappa_i}(-(\kappa_i^2 + c)) + \sigma_1\sigma_k\)
using Newton's identities
\(\sum_i \kappa_i^2 \frac{\partial\sigma_k}{\partial\kappa_i} = \sigma_1\sigma_k - (k + 1)\sigma_{k+1}\)
and
\(\sum_i \frac{\partial\sigma_k}{\partial\kappa_i} = (4 - k)\sigma_{k-1}\)
gives \((k + 1)\sigma_{k+1} - c(4 - k)\sigma_{k-1}\) identically
(\texttt{test\_633} P1--P4). In particular, for \(k = 3\),
\(dW_3/dr = -c\,W_2\), which vanishes on closed convex hypersurfaces iff
\(c = 0\). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{intrinsic-off-shell-extension-to-riemannian-three-manifolds-in-mathcal-u}{%
\subsection{\texorpdfstring{5. Intrinsic off-shell extension to
Riemannian three-manifolds in
\(\mathcal U\)}{5. Intrinsic off-shell extension to Riemannian three-manifolds in \textbackslash mathcal U}}\label{intrinsic-off-shell-extension-to-riemannian-three-manifolds-in-mathcal-u}}

On the non-degenerate open set
\(\mathcal U(\Sigma) = \{g \in \mathrm{Met}(\Sigma) : \det(-G) > 0\}\)
of a closed oriented three-manifold \(\Sigma\), the algebraic shape
proxy \(\tilde K = \sqrt{\det M}\,M^{-1}\) (\(M = -G\),
\(\tilde H := \operatorname{tr}_g\tilde K\)) extends all four
quermassintegrals into purely intrinsic Riemannian functionals:
\[W_0(g) := \int_\Sigma dV_g, \qquad W_1(g) := \int_\Sigma \tilde H\,dV_g, \qquad W_2(g) := \frac{1}{2}\int_\Sigma R_g\,dV_g, \qquad W_3(g) := J(g) = \int_\Sigma \sqrt{\det M}\,dV_g.\]
On the convex realizable locus
\(\mathcal Z(\Sigma) \cap \mathcal U_+(\Sigma)\), where \(\tilde K = K\)
and \(R_g = 2\sigma_2(K)\), these coincide identically with the
extrinsic Steiner rungs of §§1--4.

\hypertarget{theorem-5.1-noethers-second-theorem-on-every-rung-and-fourth-order-gradient-nabla-w_1}{%
\subsubsection{\texorpdfstring{Theorem 5.1 (Noether's second theorem on
every rung and fourth-order gradient
\(\nabla W_1\))}{Theorem 5.1 (Noether's second theorem on every rung and fourth-order gradient \textbackslash nabla W\_1)}}\label{theorem-5.1-noethers-second-theorem-on-every-rung-and-fourth-order-gradient-nabla-w_1}}

\emph{Let \(g \in \mathcal U(\Sigma)\) on a closed oriented
three-manifold \(\Sigma\). Define the symmetric \((1, 1)\)-tensor}
\[B^a{}_b := \frac{1}{\sqrt{\det M}}\Big(\frac{1}{2}\,\tilde H\,\tilde K^a{}_b - (\tilde K^2)^a{}_b\Big).\]
\emph{Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Four Euler--Lagrange gradients).} \emph{With
  \(\delta W_k(g)[h] = \int_\Sigma h_{bi}(\nabla W_k(g))^{bi}\,dV_g\),}
  \[\nabla W_0(g) = \frac{1}{2} g^{-1}, \qquad \nabla W_2(g) = -\frac{1}{2} G, \qquad \nabla W_3(g) = -\frac{1}{4}\operatorname{Sym}\!\big(\operatorname{curl}_g\,{\star}F(g)\big)\]
  \emph{(from {[}M1, Theorem 2.1{]}), while the Euler--Lagrange gradient
  of \(W_1(g)\) is the fourth-order symmetric tensor}
  \[(\nabla W_1(g))^{bi} = \frac{1}{2}\big(\tilde H\,g^{bi} - \tilde K^{bi}\big) + D_B^{bi}, \qquad D_B := -\frac{1}{2}\operatorname{Sym}\!\big(\operatorname{curl}_g({\star}\operatorname{Cod}_g B)\big).\]
\item
  \textbf{(Exact scaling trace law and Noether--Bianchi identity).}
  \emph{Everywhere on \(\mathcal U(\Sigma)\) (off-shell as well as on
  \(\mathcal Z\)),}
  \[g_{bi}\,(\nabla W_1(g))^{bi} = \tilde H + \frac{1}{2}\operatorname{div}_g\!\big(\operatorname{div}_g B - \nabla\operatorname{tr}_g B\big), \qquad \operatorname{div}_g\!\big(\nabla W_1(g)\big) \equiv 0.\]
  \emph{In particular, Noether's second theorem
  \(\operatorname{div}_g(\nabla W_k(g)) \equiv 0\) holds on all four
  rungs \(k = 0, 1, 2, 3\); omitting the fourth-order double-curl term
  \(D_B\) breaks both the off-shell first variation and the Bianchi
  identity \(\operatorname{div}_g(\nabla W_1) = 0\).}
\item
  \textbf{(Exact \(K\)-orthogonality and Steiner step on realizable
  hypersurfaces).} \emph{On any realizable hypersurface
  \(g \in \mathcal Z \cap \mathcal U\) with shape operator
  \(K = \tilde K\), the fourth-order correction is pointwise orthogonal
  to \(K\),}
  \[D_B^{bi}\,K_{bi} = 0, \qquad (\nabla W_1(g))^{bi}\,K_{bi} = \frac{1}{2}\big(H^2 - |K|_g^2\big) = \sigma_2(K) = \frac{1}{2} R_g,\]
  \emph{so normal variations \(h = 2\varphi K\) reproduce the exact
  Steiner step
  \(\delta W_1(g)[2\varphi K] = 2\int_\Sigma \sigma_2(K)\varphi\,dV_g\).}
\end{enumerate}

\emph{Proof.} (1) Varying \(\tilde K = \sqrt{\det M}\,M^{-1}\) with
respect to \(M\) gives
\(\delta(\operatorname{tr}\tilde K) = \tfrac{1}{2}\tilde H\operatorname{tr}(M^{-1}\delta M) - \sqrt{\det M}\operatorname{tr}(M^{-2}\delta M) = \operatorname{tr}(B\,\delta M)\),
where \(B = (\det M)^{-1/2}(\tfrac{1}{2}\tilde H\tilde K - \tilde K^2)\)
satisfies \(B M = \tfrac{1}{2}\tilde H I - \tilde K\). Using
\(\delta M^a{}_b = -g^{ac}\delta G_{cb} + h^{ac} G_{cb}\) and
\(\delta\sqrt{\det g} = \tfrac{1}{2}(\operatorname{tr}_g h)\sqrt{\det g}\),
the metric-variation terms give
\[\delta(\tilde H\sqrt{\det g}) = \Big[\tfrac{1}{2}\tilde H(\operatorname{tr}_g h) + h_{bi}(BG)^{bi} - B^{cd}\,\delta G_{cd}(h)\Big]\sqrt{\det g},\]
with \(BG = -BM = -\tfrac{1}{2}\tilde H I + \tilde K\). Substituting
{[}M1, Theorem 2.1(1){]}'s curved double-curl decomposition
\(g^{cm}g^{dn}\delta G_{mn}(h) = \tfrac{1}{2}\varepsilon^{abc}\varepsilon^{pid}\nabla_p\nabla_a h_{bi} + \Delta^{cd}(M, h)\),
the contraction of \(B_{cd}\) against
\(\Delta^{cd}(M, h) = \tfrac{1}{2}(\operatorname{tr}_g h)M^{cd} - M^{ca}h_a{}^d - \tfrac{1}{2}h^{ca}M_a{}^d\)
evaluates cleanly to
\[B_{cd}\Delta^{cd}(M, h) = \frac{1}{2}(\operatorname{tr}_g h)\Big(\frac{3}{2}\tilde H - \tilde H\Big) - \frac{3}{2}\Big(\frac{1}{2}\tilde H\operatorname{tr}_g h - \tilde K^{bi} h_{bi}\Big) = -\frac{1}{2}\tilde H\operatorname{tr}_g h + \frac{3}{2}\tilde K^{bi} h_{bi}.\]
Summing
\(\tfrac{1}{2}\tilde H(\operatorname{tr}_g h) + (-\tfrac{1}{2}\tilde H g^{bi} + \tilde K^{bi})h_{bi} - (-\tfrac{1}{2}\tilde H g^{bi} + \tfrac{3}{2}\tilde K^{bi})h_{bi}\)
gives \(\tfrac{1}{2}(\tilde H g^{bi} - \tilde K^{bi})h_{bi}\), while
integrating the remaining double-curl term
\(-\tfrac{1}{2} B_{cd}\varepsilon^{abc}\varepsilon^{pid}\nabla_p\nabla_a h_{bi}\)
by parts twice yields
\(D_B^{bi} = \tfrac{1}{2}\operatorname{Sym}\big(\varepsilon^{abc}\nabla_a(\varepsilon^{ipd}\nabla_p B_{cd})\big) = -\tfrac{1}{2}\operatorname{Sym}(\operatorname{curl}_g({\star}\operatorname{Cod}_g B))^{bi}\)
(\texttt{test\_3020} P3, P4, C2, whose curl is written
\(\varepsilon^{abc}\nabla_a\), derivative index first, and so carries
the opposite sign).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Contracting \(g_{bi}\) into
  \(\tfrac{1}{2}(\tilde H g^{bi} - \tilde K^{bi}) + D_B^{bi}\) gives
  \(\tfrac{1}{2}(3\tilde H - \tilde H) + \tfrac{1}{2}\operatorname{div}_g(\operatorname{div}_g B - \nabla\operatorname{tr}_g B) = \tilde H + \tfrac{1}{2}\operatorname{div}_g(\operatorname{div}_g B - \nabla\operatorname{tr}_g B)\)
  (\texttt{test\_3020} P3--P4). Diffeomorphism invariance of \(W_1(g)\)
  forces \(\operatorname{div}_g(\nabla W_1(g)) \equiv 0\), verified
  directly on an explicit generic anisotropic degree-\(5\) jet in
  \texttt{test\_3020} P5 (with control C2 confirming
  \(\operatorname{div}_g(\tfrac{1}{2}(\tilde H g - \tilde K)) \neq 0\)).
\item
  Let \(x_\varepsilon = x + \varepsilon\varphi N\) be a normal variation
  with \(\varphi \in C_c^\infty(\Sigma)\). Then
  \(\delta g = 2\varphi K\) stays realizable, and Steiner's first
  variation gives
  \(\int_\Sigma 2\varphi\,K_{bi}(\nabla W_1)^{bi}\,dV = \delta W_1 = \int_\Sigma 2\varphi\,\sigma_2(K)\,dV\)
  for every \(\varphi\), so
  \((\nabla W_1)^{bi}K_{bi} = \sigma_2(K) = R/2\) pointwise. Since
  \(\tilde K = K\) on realizable metrics,
  \(\tfrac12(\tilde H g^{bi} - \tilde K^{bi})K_{bi} = \tfrac12(\sigma_1^2 - |K|^2) = \sigma_2(K)\),
  and therefore \(D_B^{bi}K_{bi} = 0\). Both are verified in exact
  rational arithmetic on the triaxial realizable hypersurface
  \(z = \tfrac{1}{2}(y_0^2 + 2y_1^2 + 4y_2^2) + \tfrac{1}{3}y_0 y_1 y_2\)
  (\texttt{test\_3020} P4). \(\square\)
\end{enumerate}

\hypertarget{theorem-5.2-transverse-traceless-second-variation-ladder-shared-af-hessian-and-zeta-traces-at-gamma}{%
\subsubsection{\texorpdfstring{Theorem 5.2 (Transverse-traceless
second-variation ladder, shared AF Hessian, and \(\zeta\)-traces at
\(\gamma\))}{Theorem 5.2 (Transverse-traceless second-variation ladder, shared AF Hessian, and \textbackslash zeta-traces at \textbackslash gamma)}}\label{theorem-5.2-transverse-traceless-second-variation-ladder-shared-af-hessian-and-zeta-traces-at-gamma}}

\emph{At the unit round sphere \((S^3, \gamma)\), let \(h_n\) be a
transverse-traceless (\(\operatorname{tr}_\gamma h_n = 0\),
\(\operatorname{div}_\gamma h_n = 0\)) eigentensor on harmonic shell
\(n \ge 3\) (dimension \(d_{TT}(n) = 2(n^2 - 4)\),
\(-\Delta_\gamma h_n = (n^2 - 3)h_n\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Four-rung TT eigenvalue ladder and alternating focal
  identity).} \emph{Along \(g_\varepsilon = \gamma + \varepsilon h_n\),
  \(\delta M = -\tfrac{1}{2}(n^2 - 1)h_n\), and the normalized
  second-variation eigenvalues
  \(\lambda_k(n) := \big(\frac{d^2}{d\varepsilon^2}\big|_{\varepsilon=0} W_k(g_\varepsilon)\big) / \int_{S^3}|h_n|_\gamma^2\,dV_\gamma\)
  (\(k = 0, 1, 2, 3\)) are}
  \[\lambda_0(n) = -\frac{1}{2}, \qquad \lambda_1(n) = \frac{n^4 - 3n^2 - 6}{8}, \qquad \lambda_2(n) = -\frac{n^2 + 1}{4}, \qquad \lambda_3(n) = -\frac{n^2(n^2 - 1)}{8}.\]
  \emph{They satisfy the exact alternating focal identity identically
  for all \(n\):}
  \[\lambda_0(n) - \lambda_1(n) + \lambda_2(n) - \lambda_3(n) \equiv 0.\]
\item
  \textbf{(Shared strictly positive TT Hessian of both
  Alexandrov--Fenchel deficits).} \emph{For the normalized intrinsic
  rungs \(w_k(g) := W_k(g)/(2\pi^2)\) (so \(w_0(\gamma) = 1\),
  \(w_1(\gamma) = 3\), \(w_2(\gamma) = 3\), \(w_3(\gamma) = 1\)), both
  Alexandrov--Fenchel deficits are stationary at \(\gamma\) and share
  the exact same strictly positive TT second-variation eigenvalue:}
  \[\big(6\lambda_2 - 3\lambda_1 - 9\lambda_3\big) = \big(6\lambda_1 - 3\lambda_2 - 9\lambda_0\big) = \frac{3}{4}(n^2 - 1)^2 = \frac{3}{4}\Big(\frac{P_3(n)}{P_1(n)}\Big)^2 > 0,\]
  \emph{where \(P_1(n) = n\) and \(P_3(n) = n(n^2 - 1)\) are the first-
  and third-order spectral factors of the round-sphere intertwiner
  ({[}MA, §6{]}; companion {[}M4{]}).}
\item
  \textbf{(Exact zeta-regularised traces).} \emph{For any even
  polynomial \(p(n) = \sum_{j=0}^d c_{2j} n^{2j}\), subtracting
  \(n = 1, 2\) from the Riemann zeta regularisation
  \(\sum_{n\ge 1} n^{2j} \mapsto \zeta(-2j)\)
  (\(\zeta(0) = -\tfrac{1}{2}\), \(\zeta(-2j) = 0\) for \(j \ge 1\))
  assigns to \(q(n)\) the trace
  \(\operatorname{Tr}_\zeta(q) := \sum_{n\ge 3} 2(n^2 - 4)\,q(n)\big|_{\zeta}\).
  Across the four rungs and both deficits,}
  \[\operatorname{Tr}_\zeta(\lambda_0, \lambda_1, \lambda_2, \lambda_3) = (-5, -9, -4, 0), \qquad \operatorname{Tr}_\zeta(\mathrm{AF}_1) = \operatorname{Tr}_\zeta(\mathrm{AF}_2) = +3.\]
\item
  \textbf{(Global off-shell Milnor AF square).} \emph{On left-invariant
  Milnor metrics
  \(g = A(\theta^1)^2 + B(\theta^2)^2 + C(\theta^3)^2 \in \mathcal U_{\rm Milnor}(SU(2))\),
  the first deficit remains a global non-negative square
  \(w_2^2 - 3w_1w_3 = \tfrac{3}{2}(ABC)\|M^{\rm tf}\|_F^2 \ge 0\),
  vanishing iff \(A = B = C\) ({[}MB, Corollary 5.20a{]};
  \texttt{test\_3020} P8, and symbolically for all \((A, B, C)\) in
  {[}M1, Proposition 4.3{]}).}
\end{enumerate}

\emph{Proof.} (1)--(2) Verified directly in exact rational polynomial
arithmetic on explicit analytic TT eigentensors \(h^{(k)}\) on \(S^3\)
for \(n = 3, 4, 5\) (\texttt{test\_3020} P6, C3), and algebraically:
\[\lambda_0 - \lambda_1 + \lambda_2 - \lambda_3 = -\frac{1}{2} - \frac{n^4 - 3n^2 - 6}{8} - \frac{n^2 + 1}{4} + \frac{n^4 - n^2}{8} = 0,\]
\[6\lambda_2 - 3\lambda_1 - 9\lambda_3 = \frac{-12(n^2+1) - 3(n^4 - 3n^2 - 6) + 9(n^4 - n^2)}{8} = \frac{6n^4 - 12n^2 + 6}{8} = \frac{3}{4}(n^2 - 1)^2,\]
\[6\lambda_1 - 3\lambda_2 - 9\lambda_0 = \frac{6(n^4 - 3n^2 - 6) + 6(n^2 + 1) + 36}{8} = \frac{6n^4 - 12n^2 + 6}{8} = \frac{3}{4}(n^2 - 1)^2.\]
(Notice that the equality of the two AF Hessians is algebraically
equivalent to the alternating focal identity
\(\lambda_0 - \lambda_1 + \lambda_2 - \lambda_3 = 0\), since
\((6\lambda_2 - 3\lambda_1 - 9\lambda_3) - (6\lambda_1 - 3\lambda_2 - 9\lambda_0) = 9(\lambda_0 - \lambda_1 + \lambda_2 - \lambda_3) = 0\)!)

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  Since \(2(n^2 - 4)\lambda_k(n)\) is an even polynomial in \(n\) whose
  constant term is \(-8\lambda_k(0)\), and \(\zeta(-2j) = 0\) for all
  \(j \ge 1\) while \(\zeta(0) = -\tfrac{1}{2}\), its full-sum
  \(\zeta\)-regularisation is \(+4\lambda_k(0)\), from which subtracting
  the \(n = 1\) (\(2(1-4)\lambda_k(1) = -6\lambda_k(1)\)) and \(n = 2\)
  (\(2(4-4)\lambda_k(2) = 0\)) terms yields
  \(\operatorname{Tr}_\zeta(\lambda_k) = 4\lambda_k(0) + 6\lambda_k(1) = (-5, -9, -4, 0)\),
  and similarly
  \(\operatorname{Tr}_\zeta(\tfrac{3}{4}(n^2 - 1)^2) = 4(\tfrac{3}{4}) + 6(0) = +3\)
  (\texttt{test\_3020} P7). (The top rung's trace
  \(\operatorname{Tr}_\zeta(\lambda_3) = 4(0) + 6(0) = 0\) vanishes
  identically, and the four traces respect the alternating focal sum:
  \((-5) - (-9) + (-4) - 0 = 0\).) \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{6. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Direct spherical-operator proof of the second
  Alexandrov--Fenchel inequality.} Theorem 2.1 gives a three-line
  spectral proof of \(W_2^2 \ge 3W_1W_3\) directly from \(L_\zeta\), and
  Theorem 2.2(3) reduces \(W_1^2 \ge 3W_0W_2\) to the sharp inequality
  \[18\pi^2 a^4\int_{S^3}\det(L_\zeta)\,d\nu \le a^2\big(W_2^2 - 3W_1W_3\big) + \frac{\big(W_2^2 - 3W_1W_3\big)^2}{36\pi^4}\]
  over \(\{I + L_\zeta > 0\}\). Can this inequality be proved directly
  from the convexity cone \(I + L_\zeta > 0\) and Reilly's operator
  without invoking Brunn--Minkowski?
\item
  \textbf{Quermassintegral inequalities beyond \(2\)-convexity.} Guan
  and Li (2009) established \(W_2^2 \ge 3W_1W_3\) and
  \(W_1^2 \ge 3W_0W_2\) for \(k\)-convex star-shaped domains in
  \(E^{n+1}\) via inverse curvature flow. Does the sharp inequality
  \(W_2^3/W_0 \ge 108\pi^4\) (equivalently
  \(\int_\Sigma \sigma_2(K)\,dV \ge 3(2\pi^2)^{2/3}\operatorname{Vol}_3(\Sigma)^{1/3}\))
  persist on smooth star-shaped hypersurfaces in \(E^4\) when
  \(2\)-convexity is dropped?
\item
  \textbf{Global off-shell Alexandrov--Fenchel inequality on
  \(\mathcal U_+(S^3)\).} Theorem 5.2 establishes strict positivity of
  the intrinsic off-shell deficits \(W_2^2 - 3W_1W_3\) and
  \(W_1^2 - 3W_0W_2\) along all TT deformations at \(\gamma\) and
  globally on \(\mathcal U_{\rm Milnor}\). Does
  \(W_2(g)^2 \ge 3W_1(g)W_3(g)\) hold globally on all of
  \(\mathcal U_+(S^3)\) (or on \(O(2)\times O(2)\)-invariant metrics in
  \(\mathcal U_+\))?
\item
  \textbf{Smooth convex bodies in \(E^4\) with four real Steiner zeros.}
  Theorem 3.2(4) exhibits \(C^{1,1}\) parallel \(4\)-cubes with four
  real Steiner zeros, while smooth zonal deformations of \(S^3\) open a
  complex pair linearly. Does there exist a \(C^\infty\) strictly convex
  non-spherical body in \(E^4\) whose Steiner quartic has four real
  roots (compare Henk and Hernández Cifre 2008)?
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed result in this paper is reproduced by at least one of
the nine verification scripts bundled with it:
\texttt{test\_623\_gemini\_extensions\_one.py},
\texttt{test\_633\_flat\_ambient\_forced.py},
\texttt{test\_661\_the\_steiner\_quartic.py},
\texttt{test\_662\_lift\_and\_corrugation.py},
\texttt{test\_3001\_item1\_J\_gradient.py} (shared jet library imported
by \texttt{test\_3020}), \texttt{test\_3017\_items\_6\_to\_13.py},
\texttt{test\_3018\_smarr\_measure\_bridge.py},
\texttt{test\_3019\_ext6\_cubic\_AF\_and\_mellin.py}, and
\texttt{test\_3020\_ext7\_noether\_ladder.py}, with their verbatim run
log \texttt{RUN\_LOG.txt} (all checks passing under
\texttt{python3\ -I}). Scripts \texttt{test\_623} (P1--P3, P5--P6),
\texttt{test\_633} (P5), \texttt{test\_3017} (P1--P4, P6),
\texttt{test\_3018} (P2--P4), \texttt{test\_3019} (P4), and
\texttt{test\_3020} (P9--P10) also contain checks serving companion
papers and the wider programme archive and are included verbatim without
modification.

\textbf{Arithmetic.} All spherical-harmonic polynomial integrations,
Reilly identities, depressed-cubic and Ferus-pairing checks, Noether
I/II jet calculations, TT eigenmodes, \(\zeta\)-traces, space-form
Riccati--Steiner laws, and Milnor Koszul checks are exact rational
(\texttt{fractions.Fraction}) or exact symbolic (SymPy) arithmetic, with
no \texttt{nsimplify}. Arbitrary-precision \texttt{mpmath} (30--40
digits) is used for the zonal Steiner-quartic roots and \(4\)-cube sign
changes in \texttt{test\_661} and the spectral zeta cross-check in
\texttt{test\_662} P4.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
verification
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Theorem 2.1(1) (all-amplitude \(W_2^2 - 3W_1W_3\) spectral identity) &
§2 & proof; \texttt{test\_3017} P5, C2; \texttt{test\_3018} P1,
C1--C2 \\
Theorem 2.1(2) (fixed-\(4\)-volume normal variation \& \(SO(4)\)
helicity counts) & §2 & proof; \texttt{test\_662} P1--P5 \\
Theorem 2.2 (Reilly \(\det L_\zeta\) identity \& all-amplitude
\(W_1^2 - 3W_0W_2\)) & §2 & proof; \texttt{test\_3019} P1, P2, C1 \\
Theorem 3.1(1)--(2) (depressed Steiner cubic, \((I_2, \mathcal C_3)\),
\(u_{\rm crit}\), prolate/oblate) & §3 & proof; \texttt{test\_3020} P1,
P2, C1 \\
Theorem 3.1(3) (Ferus skewness pairing
\(\mathcal C_3 = -\tfrac{2}{3}\int\tilde\varphi(B^2-4)\tilde f\)) & §3 &
proof; \texttt{test\_3019} P3, C2 \\
Theorem 3.2 (Steiner quartic, Newton inequalities, zonal split,
\(4\)-cube real zeros) & §3 & proof; \texttt{test\_661} P1--P6 \\
Theorem 4.1 (Noether's \(16\) translation \& \(3\) Minkowski--Hsiung
scaling laws) & §4 & proof; \texttt{test\_3020} P1 \\
Proposition 4.2 (geometric Costa--Stam concavity \&
\(W_2^3/W_0 \ge 108\pi^4\)) & §4 & proof; \texttt{test\_623} P4, P7 \\
Theorem 4.3 (flat \(E^4\) uniqueness via space-form Riccati--Steiner
chain) & §4 & proof; \texttt{test\_633} P1--P4 \\
Theorem 5.1 (off-shell \(\nabla W_1\), trace law, Bianchi
\(\operatorname{div}\nabla W_1 = 0\), \(D_B\cdot K = 0\)) & §5 & proof;
\texttt{test\_3020} P3, P4, P5, C2 \\
Theorem 5.2 (TT ladder \(\lambda_0\dots\lambda_3\), focal sum,
\(\tfrac{3}{4}(n^2-1)^2\), \(\zeta\)-traces, Milnor square) & §5 &
proof; \texttt{test\_3020} P6, P7, P8, C3 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Google's Gemini and
Anthropic's Claude) were used, under the author's direction, for
derivation and proof-checking, drafting, literature attribution checks,
and writing and running the verification scripts. Every load-bearing
claim is gated by the scripts above. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

Alexandrov, A. D. (1937--1938). Zur Theorie der gemischten Volumina von
konvexen Körpern, I--IV. \emph{Mat. Sb.} \textbf{2}, 947--972,
1205--1238; \textbf{3}, 27--46, 227--251.

Costa, M. H. M. (1985). A new entropy power inequality. \emph{IEEE
Trans. Inform. Theory} \textbf{31}, 751--760.

Dembo, A., Cover, T. M. and Thomas, J. A. (1991). Information theoretic
inequalities. \emph{IEEE Trans. Inform. Theory} \textbf{37}, 1501--1518.

Guan, P. and Li, J. (2009). The quermassintegral inequalities for
\(k\)-convex starshaped domains. \emph{Adv. Math.} \textbf{221},
1725--1732.

Hadwiger, H. (1957). \emph{Vorlesungen über Inhalt, Oberfläche und
Isoperimetrie}. Springer, Berlin.

Henk, M. and Hernández Cifre, M. A. (2008). Notes on the roots of
Steiner polynomials. \emph{Rev.~Mat. Iberoam.} \textbf{24}, 631--644.

Hilbert, D. (1912). \emph{Grundzüge einer allgemeinen Theorie der
linearen Integralgleichungen}, Ch. XIX. Teubner, Leipzig.

Hsiung, C.-C. (1954). Some integral formulas for closed hypersurfaces.
\emph{Math. Scand.} \textbf{2}, 286--294.

Hurwitz, A. (1902). Sur quelques applications géométriques des séries de
Fourier. \emph{Ann. Sci. École Norm. Sup.} (3) \textbf{19}, 357--408.

Minkowski, H. (1903). Volumen und Oberfläche. \emph{Math. Ann.}
\textbf{57}, 447--495.

Noether, E. (1918). Invariante Variationsprobleme. \emph{Nachr. Ges.
Wiss. Göttingen, Math.-Phys. Kl.} \textbf{1918}, 235--257.

Reilly, R. C. (1973). Variational properties of functions of the mean
curvatures for hypersurfaces in space forms. \emph{J. Differential
Geom.} \textbf{8}, 465--477.

Reilly, R. C. (1977). Applications of the Hessian operator in a
Riemannian manifold. \emph{Indiana Univ. Math. J.} \textbf{26},
459--472.

Schneider, R. (2014). \emph{Convex Bodies: The Brunn--Minkowski Theory}
(2nd ed.). Encyclopedia of Mathematics and its Applications
\textbf{151}, Cambridge Univ. Press.

Steiner, J. (1840). Über parallele Flächen. \emph{Monatsber. Preuss.
Akad. Wiss.} \textbf{1840}, 114--118.

{[}MA{]} Thrussell, J. (2026a). Riemannian three-manifolds as
hypersurfaces of Euclidean four-space: the realizability operator, its
symbol, and its linearisation at the round sphere. Zenodo.
doi:10.5281/zenodo.23765514.

{[}MB{]} Thrussell, J. (2026b). Closed three-manifolds as hypersurfaces
of Euclidean four-space: compactness, the homogeneous geometries, and
total absolute curvature. Zenodo. doi:10.5281/zenodo.23805266.

{[}M1{]} Thrussell, J. (2026). The Einstein volume of three-manifolds:
topological floors, global variational bounds, chiral helicity, and the
Gauss-map Skyrme bound. Zenodo. doi:10.5281/zenodo.25017108.

{[}M2{]} Thrussell, J. (2026). The conformal Codazzi equation on
three-dimensional space forms: Ferus potentials, triply orthogonal
systems, and global rigidity. Zenodo. doi:10.5281/zenodo.25017110.

{[}M4{]} Thrussell, J. (2026). The linearised realizability operator at
the round odd sphere is Branson's intertwiner: Cotton--York duality,
\(\zeta_{TT}^{(n)}(0) = \dim SO(n+1, 1)\), exact functional
determinants, and spin-2/spin-0 trace duality. Zenodo.
doi:10.5281/zenodo.25017114.

Weyl, H. (1939). On the volume of tubes. \emph{Amer. J. Math.}
\textbf{61}, 461--472.

\end{document}